\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{132F49}
\definecolor{accent}{HTML}{006656}
\hypersetup{pdftitle={One law of minimum size for first-order logic with equality},
 pdfauthor={Nikita Miropolskiy},
 pdfsubject={Equational bases modulo the structure of existential graphs},
 hypertexnames=false,colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{accent}#1\par}}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}}
\newcommand{\law}{\mathrel{\Longleftrightarrow}}
\newcommand{\eqd}{\mathrel{\sim}}
\newcommand{\hex}{O_6}
\newcommand{\ttid}[1]{\texttt{#1}}
\begin{document}
\thispagestyle{empty}
{\small\sffamily\color{accent} MATHEMATICAL LOGIC \hfill 28 December 2026\par}
{\color{accent}\rule{\linewidth}{.7pt}\par}
\medskip
{\fontsize{23}{27}\selectfont\bfseries\color{ink}
One law of minimum size for\\
first-order logic with equality\par}
\medskip
{\large Nikita Miropolskiy\par}
{\small\href{https://orcid.org/0009-0002-7493-5514}{ORCID 0009-0002-7493-5514}\par}
\bigskip
\lead{Abstract}
With the structural identities of Peirce's existential graphs fixed,
one reversible law generates first-order equivalence with equality over
nonempty domains. We prove that its size, eleven, is the least
\emph{total} size of any finite basis in Hart's first-order search class.
Three propositional tests force at least nine predicate occurrences and
negations in all, even when different laws fail different tests.
Equality and quantification each contribute at least one more.
Lean verifies the reduction to Hart's five laws and the lower bound.

\sect{1. The minimum}
Hart~\cite{hart} gives five independent laws for rewriting first-order
formulas modulo structural identity. Independence says that deleting any
one of those laws destroys completeness. It leaves open how much can be
saved by changing the laws together. For Boolean algebra, McCune et
al.~\cite{boolean} studied how short a single axiom can be. Here the
language also has binding and equality, and the graph representation
already supplies structural identities.

\lead{Theorem 1}
With the structural rules (S1)--(S4) and the schema conventions in
Section~2, a complete basis consists of the single law
\begin{equation}
\color{ink}
 x\ \law\ \exists u\,\Big[
 \neg\neg x\ \land\
 \neg\big((a=b)\land Y(a,a)\land\neg(x\land Y(b,u))\big)\Big].
 \tag{L}\label{lawL}
\end{equation}
Every finite basis $\mathcal B$ in this class satisfies
\[
         \sum_{R\in\mathcal B} s(R)\ \ge\ 11
         \ =\ s(\mathrm{L}).
\]
Thus \eqref{lawL} minimizes both the number of laws and their total size.

Here $x$ is a formula, $Y$ is a binary formula abstraction, and $u$ is
fresh. To see validity, suppose $x$ holds and choose $u=a$. If $a=b$,
the two occurrences of $Y$ agree. If $a\ne b$, the equality already
fails. Conversely the first conjunct yields $x$ by ordinary semantics.
Section~3 derives double negation from the equation itself.

\lead{The count}
The size $s(R)$ counts predicate occurrences, negations, existential
binders and independent equality edges on both sides of $R$, as in
\cite[\S5.2]{hart}. In \eqref{lawL} there are three copies of $x$ and two of $Y$.
The complete count is
\[
  \underbrace{5}_{\text{slot occurrences}}\quad+\quad
  \underbrace{4}_{\text{negations}}\quad+\quad
  \underbrace{1}_{\text{binder}}\quad+\quad
  \underbrace{1}_{\text{equality}}=11.
\]
For comparison, Hart's five laws in the order (dn), (dt), (an), (sub),
(ei) have total size \mbox{$4+7+3+4+4=22$}. The measure concerns the size of the basis. It makes no prediction about proof lengths.

\newpage
\sect{2. The calculus and the construction}

Use relational signatures and nonempty domains. The formula constructors
are $\top$, relation atoms, equality of variables, $\land$, $\neg$ and
$\exists$. Write $1=\top$, $nx=\neg x$, $0=n1$ and $xy=x\land y$.
Write $\eqd$ for the least congruence containing the structural identities
and all instances of the proposed laws. Thus replacements work in both
directions, under a negation or binder as well as in a product.

\lead{Structural identities}
We use the following structural identifications
\cite[Definition 2]{hart}.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item[(S1)] Conjunction is associative and commutative with unit $1$.
\item[(S2)] Rename bound variables without capture.
\item[(S3)] Exchange adjacent existential binders and move a factor
independent of $u$ across $\exists u$.
\item[(S4)] An equality network at one node is determined by the partition
it generates. Reflexive edges disappear, edges may be reversed or
duplicated, and $(a=b)(b=c)$ may be replaced by $(a=b)(a=c)$.
\end{itemize}
After pushing each binder to the root of its conjunction by (S3), a node
is the outermost conjunction or a conjunction inside a negation. Represent
each equality class of $r$ variables there by a spanning tree with $r-1$
edges. This gives Hart's equality cost. Conjunction, $1$ and argument
positions cost zero. In particular $x^2$ denotes two occurrences.

\lead{Laws and instances}
Each law uses at most two predicate slots, each with a fixed arity
of at most two, and at most two free object parameters. Apart from
equalities, its atoms are applications of those slots. The parameters may receive the same
variable. Substitute arbitrary formulas for the slots, with their designated
arguments replaced simultaneously and without capture. An abstraction may
ignore either argument and have extra fixed free variables. Rename the
law's bound variables away from these variables before substitution.
We use the unrestricted convention of \cite[Definition 4]{hart}, including
the supply of parameters in rewrites of sentences.

A basis must be sound and generate every valid equivalence of concrete
formulas uniformly over relational signatures. By \cite[Theorem 9]{hart}
it suffices to derive every instance of the following five laws.
\[
\begin{array}{rl@{\qquad}rl}
(\mathrm{dn}) & nnx\eqd x &(\mathrm{sub}) & (a=b)F(a)\eqd(a=b)F(b)\\
(\mathrm{dt}) & x\,n(xy)\eqd x\,ny &(\mathrm{ei}) &
 F(a)(\exists u\,F(u))\eqd F(a)\\
(\mathrm{an}) & 0x\eqd0 &&
\end{array}
\]

\lead{How the law is built}
In our notation entry 7 of Hart's propositional table
\cite[\S5.1]{hart} is $x\eqd x\,n(y\,n(xy))$. Hart pairs this equation
with double negation. We replace its first factor on the right by $nnx$.
Then we split the two occurrences of $y$ into $(a=b)Y(a,a)$ and $Y(b,u)$
and bind $u$. This gives \eqref{lawL}. The next step explains why these
changes allow us to recover both the Boolean and the first-order laws.

\newpage
\sect{3. Deriving the five laws}

\lead{Recovering the unit}
Put $t=\exists u\,1$, $f(x)=nnx$ and $d=f(1)=n0$. In \eqref{lawL} set
$b=a$ and $Y(s,v)=y$ independent of both slots. Use (S4) and pull the
whole product out of the binder by (S3), leaving $t$. Then put $y=1$.
\begin{align}
 x&\eqd t f(x)\,n(y\,n(xy)),\label{base}\\
 x&\eqd t f(x)^2.\label{sq}
\end{align}
If $nx\eqd nx'$, applying $n$ gives $f(x)\eqd f(x')$, so
\[
 x\eqd t f(x)^2\eqd t f(x)f(x')\eqd t f(x')^2\eqd x'.
\]
Thus an outer negation can be cancelled before double negation is known.

At $x=1$ equations \eqref{base} and \eqref{sq} give
$1\eqd td\,n(y\,ny)$ and $1\eqd td^2$. Multiply the former by $d$ and
use the latter. This gives $n(y\,ny)\eqd d=n0$, hence
\begin{equation}
 y\,ny\eqd0 . \label{contra}
\end{equation}
In particular $d\,nd\eqd0$ and $0d\eqd0$. Now
\[
 nd\eqd td^2\,nd\eqd td\,0\eqd td^2\,0\eqd0=n1.
\]
Cancel the outer negation to obtain $d\eqd1$. Then $t\eqd td^2\eqd1$,
so (S3) now removes vacuous binders.

\lead{Annihilation and double negation}
By \eqref{sq}, $x\eqd f(x)^2$. Since $nx\,f(x)\eqd0$ by
\eqref{contra}, we have
\[
 0 f(x)\eqd nx\,f(x)^2\eqd nx\,x\eqd0,\qquad
 0x\eqd0 f(x)^2\eqd0 f(x)\eqd0.
\]
This is (an). Put $y=0$ in \eqref{base}. Annihilation gives
$x\eqd f(x)\,n0\eqd f(x)$, proving (dn).

\lead{Deiteration}
When $vw\eqd0$, equation \eqref{base} now gives
$v\eqd v\,n(w\,n(vw))\eqd v\,nw$. Put $p=x\,n(xy)$ and $q=x\,ny$.
Then $py\eqd0$ and $qxy\eqd x^2(y\,ny)\eqd0$. Applying the implication
twice yields
\[
 x\,n(xy)=p\eqd p\,ny=q\,n(xy)\eqd q=x\,ny.
\]
This is (dt). Consequently $x\,n(x\,ny)\eqd xy$ by (dn).

\lead{The first-order laws}
Put $A=(a=b)Y(a,a)$ and $B(u)=Y(b,u)$. Law \eqref{lawL} at $x=1$
gives $1\eqd\exists u\,n(A\,nB(u))$. Since $u$ is fresh for $A$,
\[
 A\eqd A(\exists u\,n(A\,nB(u)))\eqd
 \exists u\,[A\,n(A\,nB(u))]\eqd\exists u\,[A B(u)]
 \eqd A(\exists u\,B(u)).
\]
Taking $b=a$ and $Y(s,v)=F(v)$ gives (ei). Taking $Y(s,v)=F(s)$ gives
$(a=b)F(a)\eqd(a=b)F(a)F(b)$ by vacuous quantification. Exchange $a,b$
with $F$ fixed. The two products agree by (S1) and (S4), proving (sub).

\newpage
\sect{4. Tests for a complete basis}

Fix any finite basis $\mathcal B$. In each test we change the
interpretation of some symbols while preserving every structural
identity. If all instances of every law preserve the new evaluation,
then so does every derivation. A single valid equivalence that fails
in this interpretation therefore forces some law to fail the test.

\lead{A binder and an equality}
Use the two changes of interpretation from Hart's independence
argument~\cite[\S4.4]{hart}. First interpret every existential as false.
All structural moves still preserve truth, including (S3), since both
sides of a scope change are false. Every sound schema without a binder
survives. Indeed, for fixed parameters each substituted formula still
defines an ordinary relation on its arguments. Yet $\exists u\,1\eqd1$
fails. Thus at least one law in $\mathcal B$ contains a binder.

Next use ordinary existence on two points but interpret equality as the
total relation. The structural moves are valid, and the same argument
preserves every equality-free law. Substitution fails for a predicate
holding at just one point. Hence $\mathcal B$ needs at least one equality edge
after the structural reductions of Section~2. This edge and the binder
may occur in different laws.

\lead{Projection}
Erase binders, replace equalities by $1$ and replace each predicate
slot by a propositional variable, forgetting its arguments. The projection
of each law $R$ is a Boolean identity, as seen on a one-element domain.
Write $w(R)$ for its projected cost, counting only variable occurrences
and negations. The first two tests give
\begin{equation}
 \sum_{R\in\mathcal B}s(R)\ \ge\
  \sum_{R\in\mathcal B}w(R) + 2 . \label{overhead}
\end{equation}

To test such an identity use a commutative monoid with unit $1$ and a unary
operation $n$. Assign one element to each concrete relation symbol,
regardless of arguments. Treat equality as $1$ and each binder as the
identity. Every structural move preserves this evaluation. In particular
a change of arguments in a substituted formula leaves its value unchanged.
Hence each inserted formula supplies one fixed value for its slot in
the projection. If a projected law holds under all assignments, every
instance preserves the evaluation. We may choose a signature with
enough independent relation symbols.

\lead{Three tests}
The first algebra is the hexagon $\hex$ with chains
\[
        0<p<q<1,\qquad 0<nq<np<1 .
\]
Elements interior to different chains are incomparable. Use meet for
multiplication and the order-reversing involution indicated by the names,
with $n0=1$ and $n1=0$. The other two algebras have the usual meet on
$\{0,1\}$. In each case a valid Boolean equation fails.
\[
\renewcommand{\arraystretch}{1.27}
\begin{array}{l|l|l|c}
\text{Test} &\text{Equation}&\text{Assignment}&\text{Values}\\ \hline
\hex & x\,n(x\,ny)=xy & x=q,\ y=p & q,\ p\\
I\quad(nz=z)&(n1)x=n1&x=0&0,\ 1\\
C\quad(nz=1)& nnx=x & x=0&1,\ 0
\end{array}
\]
For each of $\hex$, $I$ and $C$, some law in $\mathcal B$ must have a
projection that fails there. Different laws may witness different failures.

\lead{Two necessary negations}
A Boolean identity failing any of these tests has at least two negations.
With no negations the variable supports agree, so the identity holds
in every meet semilattice with top. Exactly one negation is impossible
by setting all variables to $1$ in the Boolean algebra.

\newpage
\sect{5. The propositional bound}

\lead{Lemma 2}
Every Boolean identity with at most four variable occurrences across its
two sides holds in $\hex$, regardless of how many negations occur.

\begin{proof}
Identifying $p$ with $q$ and $np$ with $nq$ gives a homomorphism onto
the four-element Boolean algebra. The fibres of $0$ and $1$ are singletons.
Thus a term denoting a Boolean constant has that same value in $\hex$.

For a nonconstant identity push negations to the leaves using De Morgan's
laws and involution, and simplify constants. These operations are valid
in $\hex$ and do not increase the number of leaves. With at most two
literals on each side, simplify repeated or complementary pairs. What
remains is a literal or a meet or join of literals on distinct variables.
Its Boolean table determines the operation and the signed variables up
to order.

The only remaining split is three literals against one. By duality write
$L\land T=K$ with $K,L$ literals and $T$ a two-literal expression.
The Boolean implication $K\Rightarrow L$ forces $K=L$. Then $T$ is true
whenever $K$ is true. A meet of two literals must therefore reduce to
$K$. A join is either a complementary pair or contains $K$. In all cases
the identity follows by absorption in $\hex$.
\end{proof}

\lead{Lemma 3}
A Boolean identity of cost at most eight which fails in $\hex$ holds in
at least one of $I,C$.

\begin{proof}
Lemma 2 forces at least five occurrences, leaving at most three negations.
At least two negations occur by Section~4.
The common Boolean function is nonconstant by the quotient argument.

If both sides contain negation, none is nested. A nested pair opposite a
single negation would disagree at all ones. Each side is a positive
product times negated positive products. Its positive support is the
least satisfying set of true variables, since all other variables can
be turned off in a satisfying assignment. The supports agree, so $C$
validates the identity.

Otherwise the all-ones assignment leaves just two shapes, with capitals
denoting possibly empty products or their supports,
\[
             A\,n(B\,nC_1)=E,\qquad
             A\,n(B\,nC_1\,nC_2)=E.
\]
In either case $A\subseteq E$. Equality of supports gives the test $C$.
If the inclusion is strict, setting exactly $A$ true forces $B\subseteq A$.
The first shape now gives $E=A\cup C_1$ in Boolean logic, so $I$ works.

In the second shape the Boolean left side is $A(C_1\lor C_2)$. Thus
$A\cup C_1=E\subseteq A\cup C_2$ after a possible exchange. Indeed each
union contains $E$, and making just $E$ true satisfies one of the two
products. If $A$ is empty, so is $B$, and absorption gives the identity
in $\hex$. Otherwise $A,E,C_1,C_2$ use at least $1+2+1+1$ occurrences.
Only five are available. Hence $B$ is empty and both $C_i$ are the same
single missing variable of $E$. The identity again holds in $\hex$.
\end{proof}

\lead{Proof of Theorem 1}
Choose $R\in\mathcal B$ whose projection fails in $\hex$.
Lemma~2 and Section~4 give $w(R)\ge5+2=7$. If $w(R)<9$, then by
Lemma~3 the projection holds in $I$ or $C$. A different law $S$ must
fail in that algebra, so $w(S)\ge2$ by Section~4. Hence
$w(R)+w(S)\ge7+2=9$ in this case. In either case
\[
  \sum_{T\in\mathcal B}s(T)
  \ \ge\ \sum_{T\in\mathcal B}w(T)+2
  \ \ge\ 9+2=11.
\]
The first inequality is \eqref{overhead}. Law \eqref{lawL} attains the bound. \hfill$\square$

\newpage
\sect{6. Code and formal verification}

\lead{What is checked}
The Lean 4.37.1 development uses the standard library. Its main theorem
is \ttid{HartBasis.Schema.optimal}. A basis is defined by validity and
derivability of the five schemas of Section~2 for arbitrary substitution
bodies. The theorem excludes the empty basis, exhibits a singleton of
total size eleven and proves the lower bound for every finite family
with at most two predicate slots per law. The lower bound needs no restriction on their arities
or on the number of object parameters. The syntax accepts argument lists
of any length. A concrete relation symbol can be indexed by its name and
arity. Each slot of a Hart law is always used at its declared arity.

Formulas use indices for variables, with the innermost bound variable
at index zero. Passing under a binder shifts the extra free parameters
of each supplied formula. The same instance operation is used to insert
\eqref{lawL} in the upper bound and to prove preservation in the
countermodels. In \ttid{HartBasis.Schema.candidateBasis}, validity
is proved separately from the five derivations. The derivations use only
structural steps and instances of \eqref{lawL}. Both auxiliary equations
used by the shared proof library are derived from \eqref{lawL} first.

\lead{A finite proof of the propositional bound}
The formal proof replaces the case analysis of Section~5 by a finite
certificate. For a term in two variables record its tables in the
ordinary two-element Boolean algebra, in $I$, in $C$ and in $\hex$.
There are four assignments in each two-element algebra and $36$ in
the hexagon. A term's record determines that of its negation. Two
records determine the record of their product.

Let $B_k$ collect the records of cost at most $k$. Start with the unit
at cost zero and add the two variables at cost one. Add negations from
the previous level and all products whose input costs sum to at most
the current bound. Products with the unit contribute no new records.
The cumulative counts are
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|rrrrrrrrr}
 k&0&1&2&3&4&5&6&7&8\\ \hline
 |B_k|&1&4&9&19&33&42&52&62&76 .
\end{array}
\]
Lean checks closure of the supplied lists and proves coverage by induction
on syntax. For $i+j\le8$ it checks that any pair in $B_i\times B_j$
agreeing in the Boolean table and differing in both $I$ and $C$ agrees
in $\hex$. The theorem \ttid{Schema.projectedTotal} then sums costs over
the family, distinguishing whether one law fails all tests or different
laws are needed. The theorem \ttid{Schema.minimumTotal} adds the equality
and binder costs. A separate Python program regenerates the tables
and compares every entry with the certificate.

\lead{Scope and reproduction}
The correspondence with Hart's notation, the choice of a spanning forest
for each equality network and the appeal to his completeness theorem
are mathematical steps outside Lean. From the
\href{https://github.com/nikat/ai-math-results/tree/dba4d097fe0f2e8f34f882c5f166908571807919/results/first-order-logic}{proof directory at commit \ttid{dba4d097fe0f}} run \ttid{make check} and \ttid{make replay}.

\small
\lead{Contributions}
Nikita Miropolskiy proposed the optimization problem and the hexagon
test and directed the work. OpenAI ChatGPT and Codex did most of the
research, including the construction, proofs, formalization and drafting.

\end{document}